\documentclass[11pt,letterpaper,abstract=true]{scrartcl}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[UKenglish]{babel}
\usepackage{csquotes}
\usepackage{mathtools}
\usepackage{amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{tabularx}
\usepackage{etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{
    colorlinks=true,
    linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black,
    pdftitle={Conditional Lower Bounds for Scheduling Unit Jobs with Precedence Constraints},
    pdfauthor={Klaus Jansen, Felix Ohnesorge, Corinna Wambsganz},
    pdfsubject={Exact scheduling on a fixed number of identical machines},
    pdfkeywords={precedence constraints, unit jobs, fine-grained complexity, orthogonal vectors}
}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\theoremstyle{plain}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\sched}{P_m\mid\mathrm{prec},p_j=1\mid C_{\max}}
\newcommand{\OV}{\textup{OV}}
\newcommand{\ddoi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\DeclarePairedDelimiter\abs{\lvert}{\rvert}
\title{\LARGE Conditional Lower Bounds for Scheduling Unit Jobs\\
    with Precedence Constraints}
\author{%
    Klaus Jansen\thanks{Kiel University, \href{mailto:kj@informatik.uni-kiel.de}{kj@informatik.uni-kiel.de},
    \url{https://orcid.org/0000-0001-8358-6796}}
    \and
    Felix Ohnesorge\thanks{Kiel University, \href{mailto:foh@informatik.uni-kiel.de}{foh@informatik.uni-kiel.de},
    \url{https://orcid.org/0009-0003-8023-3380}}
    \and
    Corinna Wambsganz\thanks{Kiel University, \href{mailto:cwa@informatik.uni-kiel.de}{cwa@informatik.uni-kiel.de},
    \url{https://orcid.org/0009-0002-4820-9017}}
}
\date{}
\AfterEndEnvironment{abstract}{%
    \par\smallskip
    {\small\noindent\textbf{Keywords.} Precedence constraints, unit jobs, makespan, orthogonal vectors.\par
    \smallskip\noindent\textbf{Classification.} Theory of computation, scheduling algorithms and fine-grained complexity.\par}%
}

\begin{document}
\maketitle
\begin{abstract}
  We study whether $n$ unit jobs with precedence constraints can meet
  a common deadline on $m$ identical machines. For each fixed $m\ge3$,
  put $q=2m-3$. Under the $q$-partite Orthogonal Vectors hypothesis,
  no deterministic algorithm solves this problem in $O(n^{q-\eps})$
  time for any fixed $\eps>0$, even with linearly many arcs.
  In particular, the hypothesis rules out a truly subcubic algorithm
  on three machines. We reduce $q$ lists of $N$ vectors of
  dimension $d$ to one instance with $O_m(Nd)$ jobs and arcs.
  Its optimum is the deadline or one slot later, and the undirected
  graph of the given arcs has pathwidth at most eleven. Two groups
  of chains encode $2m-4$ choices by their relative positions.
  We force two changes of position so that the interval between them
  tests a vector from one further list. The same exponent follows
  from a rate-one hypothesis for unrestricted CNF satisfiability or
  from hardness of Dominating Set at arbitrarily large fixed sizes.
  The integer $(4m-6)$-SUM hypothesis gives exponent $m-3/2$.
\end{abstract}

\section{Introduction}

Suppose that $3T$ unit jobs must finish in $T$ slots on three machines.
Every machine must work in every slot. A chain of length $T$ would fix
one job in each slot, but a shorter chain leaves a choice of where to
wait. We use the differences between the waiting times of several chains
to encode a choice from each of three lists. The problem is to prevent a
schedule from changing its choices halfway through a test.

An instance of $\sched$ consists of $n$ jobs and a directed acyclic graph
of precedence arcs. Each job occupies one machine for one slot.
For every arc $x\to y$, the slot of $x$ must be strictly earlier than
the slot of $y$. At most $m$ jobs may occupy a slot. We minimise the
last occupied slot, the \emph{makespan}, and write $\OPT$ for its minimum.
Equivalently, the decision problem asks whether $\OPT\le T$ for a given
integer $T$. Allowing real starting times gives the same optimum.
Add the machine orders of a feasible schedule to the graph and start
each job as early as its predecessors allow. The resulting starting
times are integral and no job finishes later.

For two machines, Coffman and Graham~\cite{cg} gave a polynomial-time
algorithm. For a variable number of machines the decision problem is
NP-complete~\cite{lrk}. Bodlaender and Fellows~\cite{bf} proved
$\mathrm{W[2]}$-hardness with the number of machines as parameter.
Their reduction uses the displacement of one chain relative to another
to select a vertex. Chen et al.~\cite{chkx} studied the dependence on
the parameter using linear parameterised reductions. In terms of the
number of jobs, Nederlof, Swennenhuis and W\k{e}grzycki~\cite{nsw}
gave a subexponential algorithm for $m=o(n)$. Here we ask for a
numerical lower bound on the exponent of $n$ for each individual $m$.

\subsection{Results}

In $q$-partite \emph{Orthogonal Vectors} ($q$-$\OV$) we are given $q$
lists of $N\ge1$ vectors in $\{0,1\}^d$, where $d\ge1$. We may repeat
entries. The question is whether one can choose one vector $x_i$ per
list such that
\[
  \prod_{i=1}^{q}x_i(c)=0 \qquad \text{for every }c\in\{1,\ldots,d\}.
\]
Thus some chosen vector must have a zero in each coordinate. The vector
providing that zero may depend on the coordinate.

\begin{theorem}\label{thm:main}
  Fix $m\ge3$ and let $q=2m-3$. In $O_m(Nd)$ word operations one can
  transform an instance of $q$-$\OV$ into a single instance of $\sched$
  with a deadline $T$, exactly $n=mT=O_m(Nd)$ jobs and $O(n)$ arcs.
  Its optimum is $T$ if an orthogonal choice exists and $T+1$ otherwise.
  The undirected graph of the listed arcs has pathwidth at most $11$.
\end{theorem}

We count deterministic operations on a word RAM with logarithmic word
length, allowing constants to depend on fixed parameters. For scheduling,
$L$ denotes the binary length of the explicit lists of jobs and arcs
and the deadline. We say that a hypothesis \emph{excludes exponent}
$\beta$ if, under that hypothesis, for every fixed $\eps>0$ there is
no algorithm for the decision problem running in time
\begin{equation}\label{eq:time}
  O(L)+O_{m,\eps}(n^{\beta-\eps}).
\end{equation}
This convention allows for reading even a dense input. All our exact
lower bounds hold on the sparse instances in \cref{thm:main}, and
also apply to computing an optimum schedule.

\begin{corollary}\label{cor:ov}
  Assume that for every $\delta>0$ there is no
  $O(N^{q-\delta}\poly(d))$ algorithm for $q$-$\OV$. Then the excluded
  exponent is $q=2m-3$. The conclusion also follows from the hypothesis
  restricted to $d=\lceil\log_2^2(N+2)\rceil$.
\end{corollary}
\begin{proof}
  The reduction gives $L=O_m(Nd\log(Nd+2))$. For $0<\eps<1$, the
  construction time and \eqref{eq:time} with $\beta=q$ sum to
  $O_{m,\eps}(N^{q-\eps/2}\poly(d))$. At the indicated dimension all
  powers of $\log N$ can be absorbed in the exponent saving.
  Smaller savings suffice to rule out larger ones.
\end{proof}

For the balanced form of the vector hypothesis see
K\"unnemann and Redzic~\cite[Conjecture~9]{kr}.
The first three exponents are $3,5,7$ on three, four and five machines.
Padding with lists containing only the all-ones vector also transfers
the corresponding exponent $k$ from $k$-$\OV$ for any $2\le k\le q$.

\begin{table}[t]
  \centering
  \caption{Consequences for fixed $m\ge3$ and $q=2m-3$. Each row
    uses its own deterministic hypothesis. The parameter $t$ is a
    positive integer.}\label{tab:bounds}
  \smallskip
  \begin{tabular}{@{}lcl@{}}
    \toprule
    Hypothesis & Excluded exponent & Proof\\
    \midrule
    $q$-partite Orthogonal Vectors & $q$ & \cref{cor:ov}\\
    Unrestricted CNF-SAT of rate one & $q$ & \cref{prop:sat}\\
    Dominating Set at arbitrarily large sizes & $q$ & \cref{cor:ds}\\
    Dominating Set at size $q(tq-1)$ & $q-1/t$ & \cref{thm:group}\\
    Integer $2q$-SUM & $q/2$ & \cref{thm:sum}\\
    \bottomrule
  \end{tabular}
\end{table}

\Cref{tab:bounds} lists other routes to the lower bounds. For example,
on three machines the hypotheses for Dominating Set at sizes $6$ and
$15$ give exponents $2$ and $5/2$, respectively. We determine which
group sizes give the strongest bounds for each fixed source parameter.
We also show that the full exponent $q$ persists for constant additive
error. More generally the bound for additive error $O(n^\alpha)$ is
$q(1-\alpha)$ whenever this is greater than one.

\subsection{How to obtain one more choice}

Put $r=m-2$. Read one part of a schedule from the beginning and the
other from the end. In either direction one chain, the \emph{anchor},
gives a reference position for $r$ other chains, the \emph{selectors}.
When all these chains advance, $m-1$ machines are occupied and one is
free. Extra jobs on the selectors encode bits by the positions at which
they need this last machine. Jobs with a predecessor on the left and a
successor on the right test corresponding bits in the two parts together.

This accounts for $2r$ lists. To select a vector from list $2r+1$,
we write that list on the anchors, one vector per cycle. The left
selectors can take three relative positions, called phases $0,1,2$.
In the first and last phases every coordinate test has room to spare.
Only phase $1$ tests orthogonality. We force a schedule to start in
phase $0$, finish in phase $2$ and spend at least one complete cycle
in phase $1$. Conversely, the schedule may choose any one of the
desired cycles for this intermediate phase, as in \cref{fig:phase}.

\begin{figure}[ht]
  \centering
  \begin{tikzpicture}[x=1.62cm,y=.62cm,font=\small]
    \foreach \i/\j/\s in {0/-1/0,1/0/0,2/1/1,3/2/2,4/3/2} {
      \ifnum\i=2
        \fill[blue!12] (\i,0) rectangle ++(1,2.4);
      \else
        \fill[black!4] (\i,0) rectangle ++(1,2.4);
      \fi
      \draw[black!50] (\i,0) rectangle ++(1,2.4);
      \node at (\i+.5,1.8) {$\j$};
      \node at (\i+.5,.6) {$\s$};
    }
    \node[anchor=east] at (-.07,1.8) {Cycle $j$};
    \node[anchor=east] at (-.07,.6) {Left phase};
    \draw[black!35] (0,1.2) -- (5,1.2);
    \foreach \i in {2,3} {
      \draw[blue!45!black,very thick] (\i,0) -- (\i,2.4);
      \draw[blue!45!black,->] (\i,3.2) -- (\i,2.52);
    }
    \node[anchor=south,blue!45!black] at (2.5,3.15) {Extended markers};
    \draw[blue!45!black] (2,-.12) -- (2,-.36) -- (3,-.36) -- (3,-.12);
    \node[anchor=north] at (2.5,-.4) {Test vector $1$};
  \end{tikzpicture}
  \caption{A witness with $N=3$. Cycle $j$ represents entry $j\bmod N$
    of the additional list. The two end cycles let us bracket even
    entry $0$ or $N-1$ by two changes.}\label{fig:phase}
\end{figure}

The difficulty is to enforce these changes using only precedence arcs.
We insert a short piece of the anchor, a \emph{marker}, at each
boundary between consecutive left cycles. Two slots suffice at an
unchanged boundary. A third slot allows a change by one phase.
Counting the work before and after the cycles will leave precisely two
extra slots. We must also rule out schedules that spend those slots
inside cycles or distribute the jobs of one selector level across
several slots. This is the purpose of the counts in
\cref{sec:counts,sec:changes}.

\section{The scheduling instance}\label{sec:construction}

We give the construction for \cref{thm:main} directly for all $m\ge3$.
For $m=3$ each side has just one selector and there are no comparisons
between selectors. Number the entries of every list from $0$ to $N-1$.
Assign the first $r$ lists to the left selectors and the next $r$ to the
right selectors. We call the last list the \emph{additional list}.

\subsection{Chains and time directions}

We describe both sides in local order, denoted by $\prec$. In a schedule
of length $T$ local slot $t$ is physical slot $t$ on the left and
$T+1-t$ on the right. Reverse every right-hand local arc to obtain a
physical arc. In particular, a job locally after an anchor job on each
side has a predecessor on the left and a successor on the right.
The instance contains no release dates or individual deadlines.

A \emph{frame} consists of $P$ successive indices $fP+1,\ldots,(f+1)P$.
A \emph{cycle} consists of $R$ frames and has length $Q$. Use the following
integer parameters. The large spacings keep the positions used in
different tests disjoint.
\begin{equation}\label{eq:params}
  \begin{gathered}
    P=10^6m^2,\qquad R=1000m(d+4r+1),\qquad Q=PR,\qquad B=128mNQ,\\
    H=8B,\qquad K=16B,\qquad J=24B,\qquad \ell=32B,\\
    D=\ell+B,\qquad M=N+1,\qquad T=2D+1+M+2 .
  \end{gathered}
\end{equation}
On each side make an anchor chain $A_1,\ldots,A_\ell$ and $r$
selector chains $X_{i,1},\ldots,X_{i,\ell}$ for $1\le i\le r$.
We suppress the side in the notation. These jobs are the \emph{primaries}.
On each selector give four levels per frame a second job, a \emph{bump}.
Level $b$ consists of $X_{i,b}$ and its bump, if present. Add all arcs
from each level to the next. The two jobs of a double level are
incomparable. If the preceding and following primaries run two slots
apart, both jobs must run in the intervening slot.

Cycle $j$ starts at index $K+jQ+1$. On each selector encode the vector
of index $j\bmod N$ of its own list in every cycle contained in
$[K-3B+1,K+3B]$. All other selector frames are guards. On the anchors
the \emph{active cycles} are $j=-1,0,\ldots,N$. In cycle $j$ the pair
of anchors uses vector $j\bmod N$ of the additional list.

At each of the $M$ boundaries between consecutive active cycles on the
left, let $b$ be the last index of the preceding cycle. Replace $A_b$
by two successive chain vertices $A_b^-\prec A_b^+$. These need not run
in consecutive slots. Incoming arcs use the first vertex and outgoing
arcs the second. Add $m$ independent \emph{supplements}, each strictly
between $A_{b-1}$ and $A_{b+1}$. The two vertices and their supplements
form a marker. Logical indices, frames and cycles retain their original
numbering. There are no markers on the right.

\paragraph{Jobs at the two ends and in the middle.}
Let
\[
  \rho=4/P,\qquad w=1+\rho,\qquad a=m-rw=2-r\rho,\qquad C=mB/2.
\]
A selector uses $wP$ jobs per frame. If all chains advance together,
the number of free places per frame after these jobs and the anchor is
$(a-1)P=P-4r$. Set
\[
  F=(a-1)H+C,\qquad G=(a-1)(\ell-J)+mB-C .
\]
Add $F$ outer jobs per side, each locally before $A_{H+1}$ on that
side. Add $2G+3m-1$ middle jobs, each locally after $A_J$ on both sides.
Finally, add one \emph{barrier} job locally after the last primary of
every chain on both sides. Thus the barrier separates all left chain
jobs from all right chain jobs, including the bumps. The counts are
integral by \eqref{eq:params}.

\subsection{Positions within a frame}\label{sec:positions}

We now specify the bumps and the remaining jobs. The following convention
translates positions into arcs. To confine a job to an interval of
logical indices $[x,y]$, give it the bounds $A_{x-1}\prec \text{job}
\prec A_{y+1}$. The bounds refer to the chain vertices specified above
when an endpoint is a marker. A \emph{mask} at $x$ uses $[x,x]$.
In an uninterrupted part of the anchor the mask occupies exactly the
slot of $A_x$. An \emph{open} position has no mask.

For a selector primary simultaneous with an ordinary anchor job, its
\emph{displacement} is its index minus the logical anchor index.
The intended displacements in an active cycle are $h_iQ+\eta_i$,
where $h_i$ is an integer and the residues satisfy
\begin{equation}\label{eq:phase}
  (\eta_1,\ldots,\eta_r)=(2s,s,\ldots,s),\quad s\in\{0,1,2\}
  \quad\text{on the left},\qquad \eta_i=0\quad\text{on the right}.
\end{equation}
A bump prescribed at position $p$ then appears at $p-\eta_i$ modulo $P$,
using representatives $1,\ldots,P$. Selector $1$ always has bumps at
$1,3$. The positions seen on the anchor are
\[
   \{1,3\},\qquad \{1,P-1\},\qquad \{P-3,P-1\}
\]
in phases $0,1,2$, respectively. Positions near the end come from the
next selector frame. This pair is the only one that crosses a frame
boundary.

Within each encoded cycle, beginning at frame $3$ in one-based numbering,
put $4(r-1)$ comparison frames followed by $d$ data frames in coordinate
order. Replace all comparisons on the right by guards. Every other
frame of the cycle is a guard. Use this same pattern on the active
anchor cycles. For the positions below put
\[
  g_i=1000mi,\quad l_i=20000m^2+100i,\quad u_i=30000m^2+100i,
  \quad z=40000m^2,\quad v=P/2 .
\]

\paragraph{Guards.}
In a selector guard put two bumps at $g_i,g_i+40i$. For $i>1$ put
the other two at $g_i+200m,g_i+200m+10$. On selector $1$ these
other bumps are the pair at $1,3$ already specified.
In an active anchor guard, open the union of the translated guard
positions over the allowed phases in \eqref{eq:phase} and mask the
rest. If $f$ positions are open, add $f-4r$ jobs confined to the frame.
At a marker omit the mask at position $P$ and confine the $f-4r$ jobs
to positions $1,\ldots,P-1$ by using $A_b^-$ as their strict upper bound.

The first and last $600m$ anchor frames in $[H+1,J]$ are
\emph{exterior guards}. Open only the positions of one phase and mask
the rest. Initially the phase is zero on both sides. Finally it is two
on the left and zero on the right. Each exterior region has length
$600mP<B$ and is disjoint from the active cycles. In every remaining
anchor frame in $[H+1,J]$ outside the active cycles and exterior guards
put $P-4r$ jobs confined to the whole frame. We call these frames
\emph{flexible}. There are no frame requirements on the anchors
outside $[H+1,J]$.

\paragraph{Comparisons.}
In every comparison or data frame the first two bumps are at $1,3$
for selector $1$ and at $l_i,l_i+10$ for selector $i>1$.
Write $d_1=2$ and $d_i=1$ for $i>1$. For each $i>1$ and each
$t\in\{1,2\}$ use one comparison frame for each of the orders
$(j,k)=(1,i),(i,1)$, in lexicographic order of $i,t$ and then in
the order just given. Put the remaining bumps of the two participants
at
\[
  \begin{array}{ll}
    \text{selector }j\colon & u_j,\quad z+d_j(t-1),\\
    \text{selector }k\colon & u_k,\quad z+30+d_k t .
  \end{array}
\]
Every other selector $i'$ uses $u_{i'},u_{i'}+10$.
Open the union of the translated positions over all three common
phases and mask the rest. If $f$ positions are open, of which $f_0$
belong to $[z,z+30]$, put $f_0-1$ jobs in that interval and
$f-4r-(f_0-1)$ jobs in the whole frame, using the confinement arcs.

To see the effect, suppose that the individual residues have the
form $\eta_i=d_i s_i$ with $s_i\in\{0,1,2\}$. The two bumps near
$z$ and $z+30$ lie in $[z,z+30]$ precisely when $s_j<t$ and
$s_k\ge t$, respectively. For a common phase exactly one is inside.
The other $4r-1$ bumps then occupy distinct open positions outside,
so both job counts are nonnegative and all the jobs fit.
Conversely, only one place in the interval remains for bumps after
its confined jobs. If $s_1\ne s_i$, one of the two orders and one
of the thresholds put both bumps inside. Thus the comparisons force
all $s_i$ to agree whenever the levels and masks run at their prescribed
positions.

\paragraph{Data frames.}
The last pair of bumps represents the bit in the given coordinate
of the selector's vector. Use the positions in the following table.
\begin{center}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Selector & Bit zero & Bit one\\
    \midrule
    $1$ & $u_1,u_1+1$ & $v+3,v+4$\\
    $i>1$ & $u_i,u_i+1$ & $v+10i,v+10i+1$\\
    \bottomrule
  \end{tabular}
\end{center}
There are no masks in an anchor data frame. Call positions $v+1$
through $P$ \emph{late}. Confine $P-v-(2r+1)$ jobs to the late
positions on the left and $P-v-2r$ on the right. For each corresponding
pair of data frames add
\[
                    S=2v-4r+1
\]
\emph{shared jobs}, locally after the anchor immediately preceding
the frame on both sides. If the additional vector has a one in this
coordinate, require one of these jobs to be locally after position
$v$ on both sides instead. We call this job restricted. Its interval
extends from the late part of the left frame to the late part of the
right frame in physical order. We will prove that it must use one of
these two late parts.

\begin{lemma}\label{lem:test}
  Suppose the chains advance together in a pair of data frames with
  the displacements in \eqref{eq:phase}, and the bumps run with their
  primaries. After placing the late confined jobs there are $S$ free
  places in the pair. Its shared jobs fit there in either extreme left
  phase. In phase $1$ they fit there exactly when at least one of the
  $2r+1$ bits is zero.
\end{lemma}
\begin{proof}
  The positions belonging to distinct selectors are disjoint in each
  allowed phase. Each frame has one spare machine per slot before
  placing the bumps. Selector $1$ on the left uses the following
  numbers of late places.
  \begin{center}
    \begin{tabular}{@{}lccc@{}}
      \toprule
      Left phase $s$ & $0$ & $1$ & $2$\\
      \midrule
      Bumps from positions $1,3$ & $0$ & $1$ & $2$\\
      Total for a zero & $0$ & $1$ & $2$\\
      Total for a one & $2$ & $3$ & $2$\\
      \bottomrule
    \end{tabular}
  \end{center}
  Indeed, for a one the pair at $v+3,v+4$ moves to $v-1,v$ in phase
  $2$. Every other left selector and every right selector uses two
  late places for a one and none for a zero. The late jobs therefore
  fit, since the bounds on the numbers of late bumps are $2r+1$ and
  $2r$, respectively. Subtracting all $4r$ bumps per side and the
  confined jobs leaves $v-2r+1$ places on the left and $v-2r$ on the
  right. In an extreme phase at least one late place remains on the
  left. In phase $1$ the pair has a late vacancy exactly when one of
  the selector bits is zero. Such a vacancy is required precisely
  when the additional bit is one.
\end{proof}

\paragraph{Example on three machines.}
Let the left and right selectors present $(1,0)$ and $(1,1)$, and
let the additional vector be $(0,1)$. In phase $1$ the first coordinate
uses all three late places available to bumps on the left and both on
the right. The additional bit is zero, so none of the shared jobs
requires a late place. In the second coordinate the left selector
uses just one late place, leaving room for the restricted job.
Changing the additional vector to $(1,1)$ would make the first
coordinate fail. Thus the two coordinates can rely on different
vectors for their zero.

\subsection{Size and structure of the graph}\label{sec:graph}

Each ordinary guard, comparison or flexible frame contributes $P-4r$
anchor-related jobs besides the anchor itself. Each data pair contributes
$2(P-4r)$, including its shared jobs. At a marker the extra anchor vertex,
the omitted mask and the supplements give a net increase of $m$ jobs.
Since
\[
   (1+rw)\ell+F+(a-1)(J-H)+G=mD ,
\]
the two sides together, including the barrier, have $2mD+mM+3m=mT$
jobs. The arcs are acyclic. In local order insert jobs with two anchor
bounds between their endpoints, outer jobs before the anchor and
bumps at their levels. In physical order all connections between the
sides go from left to right. There are a constant number of arcs per
job on average, since consecutive selector levels have size at most
two and only the single barrier needs arcs to all chains. Simple loops
over the frames and their positions construct the instance in
$O_m(Nd)$ word operations. The lengths and the number of operations
are bounded by $N$ times a polynomial in $m$ and $d$ even when $m$
varies.

\begin{lemma}\label{lem:pw}
  The undirected graph obtained by forgetting the directions of the
  listed arcs has pathwidth at most $11$.
\end{lemma}
\begin{proof}
  We describe a sequence of bags of at most twelve vertices. Each
  vertex occurs in a nonempty interval of bags and the endpoints of
  each edge occur together in some bag. This gives the claimed width,
  which is the maximum bag size minus one.

  Sweep both anchors in increasing logical index. In the block of
  bags for index $x$ keep the anchor vertices at indices $x-2,x-1,x$
  on both sides, ignoring missing indices. These are at most seven
  vertices since only the left anchor has markers and two markers are
  more than three indices apart. This covers the chain edges and
  retains both bounds of masks and supplements when their later bound
  is reached.

  For every longer confinement with anchor bounds at $a'<b'$, retain
  its lower bounding vertex from block $a'$ through block $b'$.
  Outside the last three indices this takes at most two further
  vertices per side. Indeed, for a frame $[fP+1,(f+1)P]$ all bounds
  lie in $[fP,(f+1)P+1]$. Where two such expanded frames overlap,
  the lower bounds from the later frame still lie among the last
  three indices if they have been reached. A single frame uses at
  most one whole-frame interval and one shorter interval, for a
  comparison or a late part. All copies of an interval use the same
  lower vertex.

  Introduce each auxiliary job for one bag in the block of its last
  anchor neighbour. The two neighbours of a shared or middle job
  have equal logical indices. This procedure uses at most $7+4+1$
  vertices per bag. Introduce the barrier last in block $\ell$ and
  keep it while processing the selectors one by one. For each selector
  append bags with two consecutive levels and the barrier. They cover
  all remaining edges and have at most five vertices.
\end{proof}

\section{Schedules for a given choice}\label{sec:witness}

\begin{lemma}\label{lem:yes}
  An orthogonal choice gives a schedule of length $T$.
\end{lemma}
\begin{proof}
  Let $j_*$ be the chosen index of the additional list. Use left
  phase $0$ before cycle $j_*$, phase $1$ in that cycle and phase $2$
  thereafter. Both boundaries exist. On each side choose
  $\Delta_i=h_iQ$ with $0\le h_i<N$ so that $(j_*+h_i)\bmod N$
  is the chosen index for selector $i$. Independently on each side set
  \begin{equation}\label{eq:delay}
    u=\frac{C+w\sum_i\Delta_i}{m},\qquad z_i=u-\Delta_i .
  \end{equation}
  The delays are integers since $wQ=(P+4)R$ is divisible by $m$ and
  $B$ is even. They lie between $B/3$ and $2B/3$, as
  $\Delta_i<NQ=B/(128m)$ and $rw<m$.

  Start the anchor after $u$ slots and selector $i$ after $z_i$ slots.
  Outside the markers run each chain without interruption, with every
  bump simultaneous with its primary. At a marker of logical index $b$
  and incoming phase $s$, the next level of selector $i$ has index
  $b+\Delta_i+\eta_i$. We give the placement explicitly.
  \begin{itemize}
    \item If the phase stays unchanged, use two slots. Place one
      anchor vertex in each and one single-job level of every selector
      in the first. Put one supplement in the first slot and $m-1$
      in the second.
    \item For a change from $s$ to $s+1$, use three slots. Selector
      $1$ runs three levels of sizes $1,2,1$, since the middle level
      has position $1$ or $3$ in its frame. In the first and last
      slots run one anchor vertex and one single-job level of each
      other selector. The loads are $m-1,2,m-1$. Fill the remaining
      places with the $m$ supplements.
  \end{itemize}
  Thus at an ordinary index $x$ the simultaneous level of selector $i$
  is $x+\Delta_i+\eta_i$, with the intended phase. The rule also
  accounts for bumps translated across a boundary. At an unchanged
  marker, for example, the next level on selector $1$ after the
  marker has position $1+2s$.

  Translations by $\Delta_i$ preserve the frame types throughout the
  active cycles. Guard masks and comparison jobs fit by construction.
  In the flexible frames the possible bumps of different selectors
  remain disjoint. In particular a guard pair lies outside all ranges
  used for data and comparisons, and only selector $1$ uses positions
  near the endpoints. Where comparisons occur, all selectors still
  in the encoding range use the same comparison frame. Thus exactly
  $4r$ places in each flexible frame are used by bumps. In the exterior
  guards the selectors are all outside the encoding range. Before
  and after $[H+1,J]$ the same separation of guard positions prevents
  collisions even when only some chains are running. By \cref{lem:test}
  all shared jobs fit in their respective pairs, since cycle $j_*$
  presents exactly the orthogonal choice.

  Through local slot $H+u$ the anchor uses $H$ places and selector
  $i$ with its bumps uses $w(H+\Delta_i)$. Thus \eqref{eq:delay}
  leaves exactly $F$ places for the outer jobs. On the right $A_J$
  runs at $J+u$, and all chains finish by $D$. On the left $A_J$
  runs at $J+u+M+2$, and the chains finish by $D+M+2$.
  On the right the number of places after $A_J$ through slot $D$
  left by the chains and bumps is
  \[
     m(D-J-u)-(1+rw)(\ell-J)+w\sum_i\Delta_i=G .
  \]
  On the left the suffix has the same length for its own $u$.
  By $A_J$ the final phase has advanced the selectors by $2(r+1)$
  additional levels and included two extra bumps at positions $1,3$
  of selector $1$. Hence the left suffix offers $G+2m$ places.
  Fill these suffixes with middle jobs and put the barrier and the
  last $m-1$ middle jobs in physical slot $D+M+3$.
\end{proof}

\begin{lemma}\label{lem:gap}
  Every instance constructed above has a schedule of length at most $T+1$.
\end{lemma}
\begin{proof}
  Take all $\Delta_i=0$. Change directly from phase $0$ to phase $2$
  at one arbitrary marker, keeping all other markers unchanged. Use
  five slots at this marker. Selector $1$ runs levels $b$ through $b+4$
  of sizes $1,2,1,2,1$. Each other selector runs three single-job levels
  in slots $1,3,5$. Put the anchor vertices in slots $1,5$. The loads
  are $m-1,2,m-2,2,m-1$. The $m$ supplements fit, leaving exactly $m$
  places idle. The next levels have the required displacements $4$
  and $2$, respectively. By \cref{lem:test} every data pair now fits
  regardless of its bits. Compared with \cref{lem:yes}, the left $A_J$
  and the barrier both move one slot later. The suffix counts are
  unchanged. Read right local time from the end of the new horizon.
\end{proof}

\section{What an uninterrupted cycle encodes}\label{sec:clean}

Fix a schedule of length $T$. Every primary of index $b$ runs between
local slots $b$ and $b+2B+M+2$. Indeed, a chain suffix of length at
least $\ell-b$, the barrier and an entire opposite chain must follow
it in local order. In particular, whenever two primaries run together
their indices differ by at most $2B+M+2$. All portions of selectors
seen in active cycles, with a frame to spare, lie inside the encoding
range, since
\[
           (N+1)Q+2B+M+2+P<3B .
\]
Similarly, in the exterior guards every selector is outside the encoding
range. We use both facts even for schedules containing interruptions.

Call an active cycle \emph{clean} on its side if every primary chain
on that side advances in every slot from the first through the
penultimate logical anchor job of the cycle, inclusive. The last
index is omitted so that a marker at the boundary can use several
slots. On this uninterrupted interval the displacement of selector
$i$ is a constant $\delta_i$.

\begin{lemma}\label{lem:guard}
  Consider an anchor guard frame in an uninterrupted interval, with
  the neighbouring slots also uninterrupted. Suppose the corresponding
  portion of each selector, extended one slot at both ends, consists
  only of guard levels. Then $\delta_i$ modulo $P$ belongs to the
  allowed residues for selector $i$ in that guard. In particular,
  an exterior guard determines all residues uniquely.
\end{lemma}
\begin{proof}
  All bumps and masks in the frame are forced to run with their
  primaries, which leave just one free machine in each slot. On the
  circle of positions modulo $P$, selector $i$ presents two bumps at
  directed distance $40i$. Both must occupy open positions.

  To identify this pair, group together the translates of each guard
  pair over the permitted phases. The groups near the boundary, near
  $g_j,g_j+40j$ and near $g_j+200m,g_j+200m+10$ are separated from
  one another by more than $40r+4$, by \cref{sec:positions}. The group
  meeting the boundary and each group belonging to an extra pair have
  circular span at most $14$. Within the group at $g_j,g_j+40j$,
  distances in the forward direction between its two parts lie in
  $[40j-4,40j+4]$, and each part has span at most four. The reverse
  distances between the parts exceed $40r$. Thus distance $40i$
  requires $j=i$ and the same translation at both ends. This gives
  the asserted residue.
\end{proof}

\begin{lemma}\label{lem:alignment}
  In a clean cycle, $\delta_i=h_iQ+\eta_i$ for integers $h_i$ and
  residues as in \eqref{eq:phase}, with a common phase on the left.
\end{lemma}
\begin{proof}
  There is an interior anchor guard to which \cref{lem:guard} applies.
  Indeed, for each selector a comparison or data frame modulo $R$
  excludes at most three candidate frames after translation and
  extension by one slot in each direction. Accounting also for the
  first and last anchor frames and the anchor's own non-guard frames
  excludes at most
  \[
               2+(3r+1)(d+4r)<R
  \]
  candidates. We obtain $\delta_i=k_iP+\eta_i$, initially with an
  individual allowed residue for each selector.

  After these small translations, every bump except the pair at $1,3$
  stays strictly inside its corresponding frame. Every comparison or
  data frame of a selector has such a bump in a range masked in an
  anchor guard. This would give a collision even in the first or last
  frame of the cycle, since the positions used are far from both
  ends. Hence translation by $k_i$ frames maps anchor guards to
  selector guards. The two sets of guards have the same size modulo
  $R$. Their complement is a single nonempty proper run of consecutive
  frames, with a unique first frame after a guard. A translation
  preserving this run is zero modulo $R$. Thus $k_i$ is a multiple
  of $R$. The comparison frames now match, so the two threshold tests
  for each $i>1$ force its phase to equal that of selector $1$.
  On the right every residue was already zero.
\end{proof}

\section{Counting interruptions}\label{sec:counts}

A marker interval consists of \emph{all} slots strictly between
$A_{b-1}$ and $A_{b+1}$ at its boundary $b$, including any slots in
which the anchor waits. All other slots on that side are ordinary.
In an ordinary slot count one \emph{miss} for each primary chain on that
side that does not advance. We count only within the ranges between
the cuts specified below.

\subsection{The cost of a marker}

At a cut after $t$ local slots outside marker interiors let $h$ be
the number of completed logical anchor indices, $c$ the number of
completed markers and $p_i$ the number of completed primaries of
selector $i$. Use cuts immediately before or after an entire marker
interval when measuring its change. Put $\delta_i=p_i-h$ and define
\begin{equation}\label{eq:potential}
  \Psi=m(t-h-c)-w\sum_i\delta_i
       =a(t-h)+w\sum_i(t-p_i)-mc .
\end{equation}
An ordinary anchor miss increases $\Psi$ by $a$ and each ordinary
selector miss increases it by $w$, additively. Both weights exceed one.

Consider a marker interval of length $2+Y$, where $Y\ge0$. If selector
$i$ runs $1+\lambda_i$ primaries there, the change in $\delta_i$ is
$\lambda_i$. The two anchor vertices and $m$ supplements must run there.
Subtracting also the selector primaries from $m(2+Y)$ gives
\begin{equation}\label{eq:marker}
  -1\le\lambda_i\le1+Y,\qquad
  mY-\sum_i\lambda_i\ge0,\qquad
  \Delta\Psi=mY-w\sum_i\lambda_i .
\end{equation}
The middle expression bounds the number of bumps in the interval.
In particular
\begin{equation}\label{eq:cost}
  \Delta\Psi\ \ge\ \max\{-m\rho Y,\ aY-wr\}.
\end{equation}

\begin{lemma}\label{lem:cost}
  Write $\gamma=1-(r+1)\rho=m-w(r+1)$. A marker between two clean
  cycles, or any marker with $Y>r$, has cost $\Delta\Psi\ge\gamma Y$.
  At a boundary between clean cycles with $Y=0$ every $\lambda_i$ is
  zero. On ranges enclosing all active cycles the total increase in
  $\Psi$ on both sides is at least $(1-2m\rho r)$ times the number of
  ordinary misses.
\end{lemma}
\begin{proof}
  If $Y>r$, then $aY-wr=\gamma Y+w(Y-r)$ suffices. Otherwise consider
  a marker between clean cycles with phases $s,s'$. The primaries at
  the two neighbouring ordinary anchor jobs have the displacements
  of \cref{lem:alignment}. Since $\abs{\lambda_i}\le r+1$, their
  whole-cycle offsets cannot change. Thus
  $\lambda_1=2(s'-s)$ and $\sum_i\lambda_i=(r+1)(s'-s)$.
  The bound $\lambda_1\ge-1$ rules out a decrease. For $Y=0$ the sum
  cannot be positive, and for $Y=1$ it cannot reach $2(r+1)>m$.
  For $Y\ge2$ the phase difference is at most two. In all cases
  $s'-s\le Y$, which proves the cost bound by \eqref{eq:marker}.

  The remaining markers have $Y\le r$ and cost at least $-m\rho r$
  by \eqref{eq:cost}. Each has a neighbouring cycle with an ordinary
  miss. Assign the possible loss to one such miss. A miss can be
  assigned at most twice, once from each boundary of its cycle.
  Summing proves the last assertion.
\end{proof}

\subsection{Two cuts on each side}

Through a cut as in \eqref{eq:potential}, let the total number of
selector jobs, including bumps, be $w\sum_i p_i+e$. Then
$\abs{e}\le6r$. Indeed, each complete frame has four bumps, the
incomplete frame contributes a discrepancy of at most four, and
at most one level per selector can be split across the cut. In
particular, the bump count through the cut differs by at most one
per selector from that obtained by counting the levels through $p_i$.
Removing all chain jobs and bumps leaves capacity
\begin{equation}\label{eq:cut}
  mt-h-c-w\sum_i p_i-e=(a-1)h+\Psi+(m-1)c-e .
\end{equation}

\begin{lemma}\label{lem:budget}
  On each side one can choose a first cut in the initial exterior
  guards and a second cut in the final exterior guards, both at
  frame ends, such that
  \begin{equation}\label{eq:budget}
    \sum_{\textup{sides}}(\Psi_{\mathrm{second}}-\Psi_{\mathrm{first}})
       \le 2\gamma .
  \end{equation}
  The selector displacements modulo $P$ are all zero at the first
  cuts and at the right second cut. At the left second cut they are
  $4,2,\ldots,2$. If equality holds in \eqref{eq:budget}, no shared
  job can run in the physical interval between the second cuts.
\end{lemma}
\begin{proof}
  First cut immediately before $A_{H+1}$ on each side. The $F$ outer
  jobs must have run, so \eqref{eq:cut} gives
  $\Psi_{\mathrm{first}}\ge C+e_{\mathrm{first}}$. Take preliminary second cuts
  just after $A_J$ on each side. The physical interval between them
  must hold every remaining chain job and bump from both sides,
  all middle jobs and the barrier. Indeed, the remaining chain jobs
  and bumps must precede the barrier in their local orders. Hence,
  using the cut variables separately on each side,
  \begin{equation}\label{eq:middle}
    \sum_{\textup{sides}}
    \left((1+rw)\ell-J-w\sum_i p_i-e+G\right)+3m
    \ \le\ m\left(T-\sum_{\textup{sides}}t\right).
  \end{equation}
  The $M$ extra anchor vertices on the left have already run.
  More explicitly, on moving $mt$ to the left inside the sum,
  each summand becomes $mD-C+\Psi+mc-e$, since $h=J$.
  With $\sum c=M$ and $T=2D+M+3$ this gives
  $\sum\Psi_{\mathrm{second}}\le2C+\sum e_{\mathrm{second}}$.
  The four cut errors bound the total increase by $24r$.
  By \cref{lem:cost} and $1-2m\rho r>0.99$ there are fewer than $25r$
  ordinary misses.

  In each exterior region partition the $600m$ frames into $200m$
  disjoint triples. At least one triple has no miss from the slot
  of its first anchor job through that of its last. Cut just after
  the middle frame of such a triple. \Cref{lem:guard} gives the stated
  residues. The neighbouring frames ensure that all bumps at the cut
  are accounted for exactly. At zero residues $e=0$. At the final
  left cut the four extra levels modulo $P$ of selector $1$ include
  two bumps, at $1,3$, while the two extra levels of every other
  selector include none. Thus
  \[
        e_{\mathrm{left,second}}=2-2(r+1)\rho=2\gamma .
  \]

  Repeat the counts at the new cuts. Through the first cut at anchor
  index $h$ the masks after $H$ up to $h$ are compulsory, as $A_{h+1}$
  runs in the next slot. They contribute $(a-1)(h-H)$ in addition to
  $F$. This gives $\Psi_{\mathrm{first}}\ge C$. At a second cut with index
  $h'$ the masks after $h'$ through $J$ have to run in the middle
  interval. Their lower bounds are at or after $A_{h'}$ and their
  upper bounds precede the barrier in local order. In \eqref{eq:middle}
  replace $J$ by $h'$ in the chain count and $G$ by
  $G+(a-1)(J-h')$ on the respective side. The same cancellation yields
  $\sum\Psi_{\mathrm{second}}\le2C+2\gamma$, proving \eqref{eq:budget}.
  Equality makes the middle count tight. It counted no shared jobs,
  so none can be in that interval.
\end{proof}

\section{Forcing the intermediate phase}\label{sec:changes}

We work between the refined cuts of \cref{lem:budget}. We first
determine the changes of the displacements as integers, since the
exterior guards only determine them modulo $P$.

\begin{lemma}\label{lem:slack}
  The net displacement changes are $4,2,\ldots,2$ on the left and
  zero on the right. Let $A_0$ and $S_0$ count ordinary anchor and
  selector misses, respectively, summed over both sides. Then
  \begin{align}
    E\coloneqq A_0+\sum_{\mathrm{markers}}Y &=2,\label{eq:extra}\\
    2A_0+S_0+\sum_{\mathrm{markers}}\left(mY-\sum_i\lambda_i\right)
      &=2.\label{eq:slack}
  \end{align}
  Moreover, equality holds in \eqref{eq:budget}.
\end{lemma}
\begin{proof}
  By \cref{lem:cost,lem:budget}, there are at most two ordinary
  misses. At most four markers are adjacent to a cycle that is not
  clean. Call a marker exceptional if it has such a neighbour and
  $Y\le r$. Each exceptional marker costs at least $-m\rho r$.
  The sum of $Y$ over all other markers is therefore at most
  $(2\gamma+4m\rho r)/\gamma<3$. Among these other markers, only
  those with $Y>0$ can change a displacement. Consequently at most
  six markers contribute, each with $Y\le\max\{r,2\}$. By
  \eqref{eq:marker} each net displacement change has magnitude at
  most $6(r+3)+2<P/2$. This identifies it uniquely from the residues
  in \cref{lem:budget}.

  The total displacement change is thus $2(r+1)$. By
  \eqref{eq:potential}, the left-hand side of \eqref{eq:budget}
  equals $mE-2w(r+1)$, giving $E\le2$. Conversely,
  \[
    2(r+1)=rA_0-S_0+\sum_{\mathrm{markers}}\sum_i\lambda_i
       \le mE .
  \]
  Since $2(r+1)>m$, we have $E=2$ and equality in \eqref{eq:budget}.
  Subtracting the displacement identity from $mE=2m$ gives
  \eqref{eq:slack}.
\end{proof}

\begin{lemma}\label{lem:two}
  There are no ordinary misses between the refined cuts. Exactly two
  markers have $Y=1$ and all the others have $Y=0$. Each of the two
  extended markers increases the left phase by one.
\end{lemma}
\begin{proof}
  We need a parity constraint even in a cycle containing a miss.
  Insert one cut at a frame end in the final guard run of each active
  left cycle. We can choose each cut so that the displacement of
  selector $1$ is even. To see this, discard the first and last
  frames of the run and any frame containing an ordinary miss. Break
  the run also at any miss between frames. The run originally had
  $R-2-4(r-1)-d$ frames. With at most two misses, one of at most
  three remaining uninterrupted stretches has more than
  $3r(d+4r)+4$ frames, by \eqref{eq:params}. As in
  \cref{lem:alignment}, at most $3r(d+4r)$ candidates meet a translated
  non-guard frame, even after extending by one slot in both directions.
  An interior candidate therefore satisfies \cref{lem:guard}, giving
  residue $0,2$ or $4$ for selector $1$. The modulus $P$ is even.

  Together with the exterior left cuts, these cuts divide the left
  side into intervals containing at most one marker each. The change
  in the first displacement is even in every interval. If an interval
  uses $e'$ units of $E$, its increase is at most $1+e'$ by
  \eqref{eq:marker}, and at most $e'$ if it contains no marker.
  Thus a positive increase needs at least one unit and can be at
  most two even if both units are available. The net increase of
  four forces exactly two increasing intervals, each containing a
  marker and spending one unit. Every other interval has change zero.

  If an increasing interval spends its unit on a marker, then $Y=1$,
  $\lambda_1=2$ and selector $1$ has no ordinary miss there. It runs
  three consecutive primaries in the marker. Its displacement just
  before the marker is zero or two modulo $P$, according as this
  is the first or the second increase. Since $b$ is a frame end,
  the middle primary has position $1$ or $3$. Its bump is forced
  into the middle slot by the adjacent primaries.

  All terms in \eqref{eq:slack} are nonnegative, so $A_0\le1$.
  At least one increasing interval therefore spends its unit on a
  marker. Its compulsory bump contributes at least one to the sum
  in \eqref{eq:slack}, ruling out $A_0=1$. Both increases must now
  use extended markers. The two bumps exhaust \eqref{eq:slack},
  whence $S_0=0$ as well. Every cycle is clean. By
  \cref{lem:alignment,lem:cost}, the whole-cycle offsets stay fixed,
  and the phase increases by one at each extended marker and is
  unchanged elsewhere.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
  It remains to decode a schedule meeting $T$. The two extended markers
  enclose at least one full cycle of left phase $1$. We show that its
  coordinate tests must all succeed.

  By \eqref{eq:slack} the two forced bumps use all marker capacity
  remaining after the anchor vertices, supplements and selector
  primaries. No job of a neighbouring level can enter a marker.
  In an unchanged marker every selector advances by one level.
  In an extended marker selector $1$ advances by three and each
  other selector by two, by the phase change. Between markers,
  uninterrupted primaries force the bumps to run at their prescribed
  positions, including at the neighbours of a marker since it is full.
  Masks are fixed for the same reason. For example, a mask just
  before a marker must follow the preceding ordinary anchor job
  and finish before the first replacement vertex. All intervening
  slots except the mask's own slot belong to the full marker.

  Every complete ordinary frame between the cuts therefore has $4r$
  bumps. In flexible frames this follows from the residues, since
  only the fixed pair at $1,3$ can cross a frame boundary. Guards,
  comparisons and flexible frames use up all their remaining places
  with their own jobs. At a marker the preceding guard ends at
  position $P-1$, with the omitted mask accounted for by the marker.
  The middle interval is full by \cref{lem:budget,lem:slack}.

  Order the data pairs from the middle outwards. A pair's shared jobs
  can use only its own frames or frames closer to the middle, by their
  two anchor bounds. Its two data frames have exactly $S$ vacancies
  after the confined jobs. The innermost pair must use all of these
  for its own $S$ jobs. Induction gives the same conclusion for each
  successive pair. In particular every restricted job must occupy a
  late position in its own pair.

  Take a phase-$1$ cycle $j$. By \cref{lem:alignment} selector $i$
  with displacement $h_iQ+\eta_i$ presents entry $(j+h_i)\bmod N$
  throughout its data frames, in coordinate order. The additional
  entry is $j\bmod N$. By \cref{lem:test} every coordinate has a zero
  among these same $2r+1$ entries. They are an orthogonal choice.
  Conversely, \cref{lem:yes} gives a schedule of length $T$ for any
  such choice. Since there are $mT$ jobs, \cref{lem:gap} gives the
  claimed two possible optima. The size and width bounds were proved
  in \cref{sec:graph}.
\end{proof}

\section{Consequences for satisfiability and additive error}\label{sec:sat}

We keep $q=2m-3$. In the reductions below, shorter nonempty lists
can be padded by repeating entries. A coordinate that is zero on
every list can be added if necessary to ensure positive dimension.

\subsection{Unrestricted clause width}

For a CNF formula $F$ with $v$ variables, define the deterministic
CNF-SAT rate as the infimum of $\lambda$ for which satisfiability is
decidable in $O(2^{\lambda v}\poly(\abs{F}))$ time on all such formulas,
where $\abs{F}$ is the binary input length. We allow
$O(v+\log(\abs{F}+2))$-bit words to address exponential memory.
We use the unrestricted-width assumption of Bringmann~\cite{bringmann}
when the rate is one. Grouping partial assignments is also central to
the reductions of P\u{a}tra\c{s}cu and Williams~\cite{pw}.

\begin{proposition}\label{prop:sat}
  If the CNF-SAT rate is at least $\xi$ and $\xi q>1$, the excluded
  scheduling exponent is $\xi q$.
\end{proposition}
\begin{proof}
  Partition the variables into $q$ blocks of size at most
  $\lceil v/q\rceil$. For each assignment to a block form a vector
  indexed by clauses. Its bit is one if the assignment makes no
  literal of that clause true. An assignment of all variables
  satisfies $F$ exactly when the corresponding vectors are orthogonal,
  since the blocks are disjoint and every literal belongs to a block.
  The number of jobs and arcs and the construction cost are
  $O_m(2^{v/q}\poly(\abs{F}))$. A scheduler of exponent $h$, including
  the input term as in \eqref{eq:time}, gives a SAT algorithm of time
  \[
       O_m\left(2^{v\max\{1,h\}/q}\poly(\abs{F})\right).
  \]
  For $h<\xi q$ this contradicts the assumed rate. The degree of the polynomial
  factor is independent of the clause width.
\end{proof}

\subsection{When the number of machines varies}

If the vector hypothesis of \cref{cor:ov} holds for arbitrarily large
odd $q$, there is no uniform algorithm of time $O(L)+f(m)n^{o(m)}$
for any computable $f$. Indeed, fix a sufficiently large such $q$
and absorb $f((q+3)/2)$ into the constant. The same argument applies
under the assumption of \cref{cor:ds}.

One can also obtain a bound from a weaker requirement on satisfiability
by restricting the dependence on $m$ outside the exponent of $n$.
Use the satisfiability hypothesis of Stearns and Hunt~\cite{sh} in
the following form. For no fixed $\eta>0$ can one decide satisfiability
of a Boolean formula of length $s$ in deterministic time
$2^{O(s^{1-\eta})}$. For this statement we use uniform algorithms
with polynomial overhead for simulation by a deterministic Turing
machine.

\begin{corollary}\label{cor:vary}
  Under this satisfiability hypothesis, for any fixed $A\ge1$ and
  $0<\delta\le1$ there is no uniform exact scheduler of running time
  \[
       O(L)+2^{O(m^A)}(n+2)^{O(m^{1-\delta})}.
  \]
\end{corollary}
\begin{proof}
  Introduce a variable for the output of each Boolean gate of the
  formula and forbid each inconsistent local truth assignment by a
  clause. Require the root to be true. With binary gates this gives
  $O(s)$ variables and clauses. Fix a rational $0<\theta<1/A$ and
  take $m=\max\{3,\lfloor s^\theta\rfloor\}$. Splitting into $2m-3$
  blocks as in \cref{prop:sat} and using the explicit lengths in
  \eqref{eq:params} gives $n,L\le 2^{O(s/m)}s^{O(1)}$ within the
  same construction time. The logarithm of the total running time
  is at most
  \[
    O\bigl(m^A+m^{1-\delta}(s/m+\log s)\bigr)
       =O\bigl(s^{A\theta}+s^{1-\theta\delta}\bigr).
  \]
  Both powers are strictly below one, even after allowing polynomial
  simulation overhead. This contradicts the hypothesis.
\end{proof}

\subsection{Additive error}

\begin{theorem}\label{thm:add}
  Suppose one of our hypotheses excludes exponent $\beta>1$ on the
  instances of \cref{thm:main}. Fix $0\le\alpha<1-1/\beta$.
  Under the same hypothesis, computing a value within $O(n^\alpha)$
  of $\OPT$ excludes exponent $\beta(1-\alpha)$, even on sparse
  graphs of pathwidth at most $13$. This includes returning a feasible
  schedule with that additive guarantee.
\end{theorem}
\begin{proof}
  Suppose the estimate takes $O(L)+O(n^h)$ time for some
  $h<\beta(1-\alpha)$. Choose a rational $t$ satisfying
  \[
      \frac{\alpha}{1-\alpha}<t<
      \frac{\beta}{\max\{1,h\}}-1 .
  \]
  Form $s=\lceil n^t\rceil$ copies of the original instance. Insert
  one job between each pair of successive copies. Give it all jobs
  of the preceding copy as predecessors and all jobs of the following
  copy as successors. The new job count is $n'=s(n+1)-1$ and there
  are $O(n')$ arcs. Appending the two adjacent separating jobs, when
  present, to all bags of each copy and concatenating the decompositions
  increases the width by at most two.

  Successive copies must run in disjoint time intervals. Concatenating
  optimum schedules attains the resulting lower bound
  $s\OPT+s-1$ on the new optimum. The error $O((n')^\alpha)$ is
  $o(s)$. For all sufficiently large $n$, comparison with
  $sT+s-1+s/2$ distinguishes $\OPT=T$ from $\OPT=T+1$, even for
  two-sided error. Finitely many smaller sizes can be solved exactly.
  Including construction and input costs, this gives an exact algorithm
  on the original family in time
  $n^{(1+t)\max\{1,h\}+o(1)}$, with limiting exponent below $\beta$.
\end{proof}

\section{Grouping choices for Dominating Set}\label{sec:ds}
A dominating set in a simple undirected graph meets the closed
neighbourhood of every vertex. The fixed-$k$ Dominating Set hypothesis
asserts that for every fixed $\delta>0$ there is no $O_k(u^{k-\delta})$
algorithm deciding whether a $u$-vertex graph has a dominating set of
size at most $k$. For background see \cite{pw,ds}. We first use the
hypothesis at one value of $k$, and then consider an unbounded family
of such values.

\begin{theorem}\label{thm:group}
  Let $k\ge3$. The fixed-$k$ Dominating Set hypothesis gives the
  excluded exponent
  \[
    \beta_q(k)=\max_{a\in\mathbb Z_{\ge1}}
                    \frac{\min(k,aq)}{a+1}.
  \]
  In particular, writing $k=bq+s$ with $0\le s<q$, this equals
  $\max\{bq/(b+1),k/(b+2)\}$. For $s=0$ the first term is larger.
\end{theorem}
\begin{proof}
  Fix $a$ and enumerate an ordered prefix of $p=\max(0,k-aq)$ vertices.
  There are $u^p$ choices. We may repeat vertices since the input graph
  can be assumed nonempty and the question is about at most $k$ distinct
  vertices. Partition the remaining $k-p$ positions into $q$ blocks of
  size at most $a$. A block of size zero has the empty tuple as its
  only choice. For a prefix $P$ and tuple $X$ on one block, use the
  binary vector indexed by vertices $v$ with entries
  \[
         x_X(v)=\mathbf{1}\{(P\cup X)\cap N[v]=\varnothing\},
   \qquad N[v]=\{v\}\cup\{w:vw\in E\}.
  \]
  We view tuples as sets in this expression. If the prefix already
  dominates $v$, all lists supply zero there. Otherwise a zero must
  come from a block dominating $v$. Thus a dominating set of size at most $k$ exists
  exactly when at least one of the resulting $q$-$\OV$ instances has an
  orthogonal choice.

  Build an adjacency matrix once. For each prefix, padding the lists to
  length $u^a$ and applying \cref{thm:main} takes $O_{k,m}(u^{a+1})$
  operations. Each scheduling instance has $O_{k,m}(u^{a+1})$ jobs and arcs. A scheduler of exponent
  $\gamma$ would give time
  \[
   O_{k,m}\bigl(u^2+u^{p+a+1}\log(u+2)
                       +u^{p+(a+1)\gamma}\bigr).
  \]
  Choose $a$ maximising the displayed ratio. It exceeds one since $a=1$
  gives at least $3/2$. Consequently $p+a+1<k$, and $\gamma<\beta_q(k)$
  contradicts the assumed lower bound. The ratio increases up to $k/q$
  and decreases thereafter as a real function of $a$. Rounding in both
  directions proves the formula, with the value zero for the unused
  choice $b=0$.
\end{proof}

For $k=bq+s$ with $b>0$ and $s>0$, enumerating $s$ vertices
improves upon a single instance precisely when $s<bq/(b+1)$.
For example $k=2q+1$ gives $2q/3$ instead of $(2q+1)/4$
for every $q\ge3$.

\paragraph{Why the dimension costs a factor of $u$.}
A direct encoding that preserves each individual choice of tuples can
require linear dimension. Let $u=2h$ and remove a perfect matching
$a_i b_i$ from a complete graph on $a_1,b_1,\ldots,a_h,b_h$.
Take an empty prefix and at least two nonempty blocks. For each
nonempty block consider the $h$
tuples consisting entirely of copies of $a_i$, one tuple per index.
Fix the empty tuple on each empty block. A selection fails to dominate exactly when
all indices agree. In any representation by one binary vector per
tuple that gives the correct answer on every selection, each
diagonal selection must have a common one. If the same coordinate
certified two different diagonal selections, a mixture of them
would also have a common one, a contradiction. Thus at least
$h=u/2$ coordinates are needed. This concerns the full relation
between tuples. An algorithm deciding only existence can discard
information about individual tuples.

\begin{corollary}\label{cor:ds}
  If the fixed-$k$ hypothesis holds for arbitrarily large $k$, the
  excluded exponent is $q$. The same conclusion follows from the
  weaker assumption that for every $0<\eta<1$ arbitrarily large fixed
  $k$ admit no $O_k(u^{(1-\eta)k})$ algorithm.
\end{corollary}
\begin{proof}
  Use a single instance with $a=\lceil k/q\rceil$. For a scheduling
  exponent $q-\varepsilon$, where $0<\varepsilon<1$, the new exponent
  is at most
  \[
   (k/q+2)(q-\varepsilon)
       \le (1-\varepsilon/q)k+2q .
  \]
  The input and construction terms are smaller for large $k$.
  Taking $\eta=\varepsilon/(2q)$ gives the contradiction once
  $k>4q^2/\varepsilon$. This argument allows the hard sizes to skip
  all multiples of $q$.
\end{proof}

\section{An independent implication from even \texorpdfstring{$k$}{k}-SUM}\label{sec:sum}
We use the following deterministic form of the $k$-SUM hypothesis for
fixed even $k\ge4$ (see \cite{sum} for the integer problem). The input
consists of $k$ lists of length $u\ge2$ and a target. All entries and
the target are integers of absolute value at most $u^{c_k}$ for a fixed
constant $c_k$. The question is whether one entry from each list sums
to the target. We assume that for some $c_k$ and every $\delta>0$
there is no $O_{k,c_k}(u^{k/2-\delta})$ algorithm. We suppress the
dependence on $c_k$ below. All logarithms are binary.

\begin{lemma}\label{lem:digits}
  For fixed $q\ge2$, a $q$-list sum instance with list length $U$ and
  $O_q(\log(U+2))$-bit integers reduces deterministically to a single
  $q$-$\OV$ instance with exactly $U$ vectors per list and dimension
  $O_q(\log(U+2))$, in $O_q(U\log(U+2))$ word operations.
\end{lemma}
\begin{proof}
  Shift all entries by the same nonnegative integer so they become
  nonnegative, increasing the target by $q$ times that integer.
  If the adjusted target is negative use an all-ones instance of
  dimension one. Write numbers in base $B=q$ and take $\ell$ digits,
  including leading zeroes, so that $B^\ell$ exceeds both the adjusted
  target and every possible adjusted sum. Denote the target digits by
  $T_0,\ldots,T_{\ell-1}$, least significant first.

  For a proposed selection let $s_j$ be the sum of its $q$ digits at
  position $j$. Ordinary addition would require
  \[
              s_j+c_j=T_j+B c_{j+1},\qquad c_0=c_\ell=0.
  \]
  Every carry is in $\{0,\ldots,q-1\}$, by induction from
  $q(B-1)+(q-1)=qB-1$. Because $B=q$, the incoming carry is
  uniquely determined by the digits at that position. Define
  \[
    I_j=(T_j-s_j)\bmod B,\qquad
    O_j=(s_j+I_j-T_j)/B ,
  \]
  using the least nonnegative residue. The numerator is a multiple
  of $B$ strictly greater than $-B$ and strictly less than $qB$.
  Both numbers are therefore valid carries. The sum is correct
  exactly when
  \begin{equation}\label{eq:localcarry}
   I_0=0,\qquad O_{\ell-1}=0,\qquad
   O_j=I_{j+1}\quad(0\le j<\ell-1).
  \end{equation}
  Necessity follows from uniqueness. For sufficiency, multiply the
  digit equations by $B^j$ and sum, cancelling the matching carries.

  Create one vector per entry. For each boundary condition in
  \eqref{eq:localcarry}, enumerate every violating $q$-tuple of digits.
  For each adjacent pair enumerate every violating $q$-tuple of
  two-digit patterns. Insert one coordinate per violation. The bit
  for an entry of list $i$ is one precisely if its indicated digit
  or digit pair agrees with the $i$th component of that violation.
  A selection has a common one exactly when it violates a test.
  The dimension is at most
  \[
               1+2q^q+(\ell-1)q^{2q}
  \]
  including an optional zero coordinate. Generating the digits once
  and filling the coordinates proves the claimed time bound.
\end{proof}

Logarithmic dimension is necessary if we must preserve the answer
for every tuple with one vector per input entry. Indeed, take
the first two lists to be $0,\ldots,U-1$, the others all zeros,
and target $U-1$. Any two distinct first-list values are distinguished
by a suitable second-list value. They must therefore have distinct
vectors, requiring at least $\lceil\log_2 U\rceil$ coordinates.

\begin{theorem}\label{thm:sum}
  Under the even $2q$-SUM hypothesis the excluded exponent is
  $q/2=m-3/2$. More generally the same exponent follows from even
  $k$-SUM for any fixed multiple $k=aq$ of $q$.
\end{theorem}
\begin{proof}
  Form $q$ groups of $a$ lists. In each group list all $u^a$ sums
  obtained by taking one entry per list. The grouping is exact since
  the groups are disjoint. Combining \cref{lem:digits,thm:main}
  uses $O_{k,m}(u^a\log(u+2))$ jobs, arcs and time. A scheduler of
  exponent $q/2-\varepsilon$ for $0<\varepsilon<1/2$ gives time
  $u^{k/2-a\varepsilon+o(1)}$, contradicting the hypothesis.
  For $a=2$ the groups simply consist of pairs.
\end{proof}

For the convention requiring distinct input positions in a single
list, one can precede this reduction by deterministic colouring.
For any $k$ distinct binary indices, at most $k-1$ bit positions
distinguish them. Indeed, while two indices agree on the selected
positions, add a position where they differ. This strictly increases
the number of classes. Enumerate these position sets and ordered
choices of $k$ distinct resulting patterns. Each gives disjoint lists
that can be padded by repetition if nonempty. There are only
$(\log(u+2))^{O_k(1)}$ trials, preserving every fixed exponent saving.

\section{Choosing the source parameter}
\label{sec:params}
For a fixed source parameter $k$, should we group all the lists in one
instance or enumerate some choices first? Conversely, how large must
$k$ be to obtain a given exponent by grouping?

\begin{proposition}\label{prop:even}
  For fixed even $k\ge4$, define
  \[
    \sigma_q(k)=\max_{a\in\mathbb Z_{\ge1}}
                  \frac{k/2-\max(0,k-aq)}{a}.
  \]
  Whenever $\sigma_q(k)>1$, the even $k$-SUM hypothesis gives
  excluded exponent $\sigma_q(k)$. Writing $k=bq+s$ as before,
  for $b>0$ this value is
  \[
   \max\left\{\frac{bq-s}{2b},\frac{bq+s}{2(b+1)}\right\}.
  \]
  For $b=0$ it is $k/2$.
\end{proposition}
\begin{proof}
  Enumerate $p=\max(0,k-aq)$ entries, one from each of $p$ lists,
  subtracting their sum from the target. Group the remaining lists
  into $q$ blocks of size at most $a$, using a single zero for an
  empty block. Padding by duplicates allows length $u^a$ throughout.
  Each trial costs $O_{k,m}(u^a\log(u+2))$ to reduce by \cref{lem:digits}.
  An exponent $\gamma$ would give total time
  $u^{p+a\max(1,\gamma)+o(1)}$. This contradicts the hypothesis
  for a maximising $a$ if $\gamma<\sigma_q(k)$ and $\sigma_q(k)>1$.
  For $a\le k/q$ the ratio is $q-k/(2a)$, which increases with $a$.
  For $a\ge k/q$ it is $k/(2a)$, which decreases with $a$.
  The two adjacent positive integers therefore suffice when $b>0$.
  If $b=0$, the maximum is attained at $a=1$. At a ratio of one the
  construction cost itself precludes this inference.
\end{proof}

\paragraph{Consequences.}
For each fixed $m\ge3$, the first even $k$ attaining $q/2$ in
\cref{prop:even} is $2q=4m-6$, since equality requires
$a=k/q$ and $q$ is odd. At $k=2q+2$ and $q\ge7$, enumerating two
entries gives $(q-1)/2$, strictly above $(q+1)/3$ from direct
grouping. For Dominating Set and a target $1<\alpha<q$, the least
integer $k\ge3$ reaching $\alpha$ in \cref{thm:group} is
\begin{equation}\label{eq:minparam}
 k_{\min}(\alpha)=\max\left\{3,
 \left\lceil\alpha\left(1+
 \left\lceil\frac{\alpha}{q-\alpha}\right\rceil\right)\right\rceil\right\}.
\end{equation}
Indeed, one needs both $aq\ge\alpha(a+1)$ and
$k\ge\alpha(a+1)$. Choose the least positive integer $a$ satisfying
the first inequality, then the least $k$ satisfying the second.

\begin{center}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Source & Fixed parameter $k$ & Excluded exponent\\
    \midrule
    Dominating Set & $2q$ & $2q/3$\\
    Dominating Set & $q(q-1)$ & $q-1=2m-4$\\
    Dominating Set & $q(2q-1)$ & $q-1/2=2m-7/2$\\
    Dominating Set & $q(tq-1)$, integer $t\ge1$ & $q-1/t$\\
    Even $k$-SUM & $2q$ & $q/2=m-3/2$\\
    \bottomrule
  \end{tabular}
\end{center}
These are individual fixed-parameter implications. No single finite
$k$ reaches $q$ by the Dominating Set grouping argument.

\subsection{Optimality within explicit grouping}
We can also bound the improvement possible by using lists of unequal
lengths and varying the grouping from one trial to the next. Fix
$u\ge2$ and write $k=bq+s$ as before. In each trial partition the $k$ input
positions into $q$ blocks, possibly differently between trials.
For each block explicitly list any subset of its indexed tuples.
Fixed guesses can be included as singleton coordinates of these
tuples. Require the products of the lists to cover all $u^k$
index tuples. Let $U_i$ be the longest nonempty list in trial $i$,
discarding trials with an empty list. Charge $(uU_i)^\gamma$ for
Dominating Set and $U_i^\gamma$ for SUM, ignoring subpolynomial
factors. This is the cost accounting of the padded reductions.
\begin{lemma}
  For $k\ge3$ and $\gamma=\beta_q(k)$ the total Dominating Set charge is
  at least $u^k$. For even $k\ge4$ and $\gamma=\sigma_q(k)$ the total
  SUM charge is at least $u^{k/2}$.
\end{lemma}
\begin{proof}
  For one trial put $x=\log_u U_i$, and let $t_j$ be its block sizes.
  Each block has at most $\min(U_i,u^{t_j})$ choices, so the trial
  covers at most $u^{g(x)}$ tuples, where
  \[
    g(x)=\sum_j\min(x,t_j)\le (q-s)\min(x,b)+s\min(x,b+1)\eqqcolon f(x).
  \]
  Indeed, transferring one position from a block at least two larger
  than another to the smaller block cannot decrease the sum of minima.
  This balances all sizes at $b,b+1$.
  For $x\ge0$ the function $f$ is piecewise linear with breakpoints
  at integers, and $f(a)=\min(k,aq)$ at nonnegative integers.
  The definitions give
  \[
     f(a)\le\beta_q(k)(a+1),\qquad
     f(a)\le k/2+\sigma_q(k)a .
  \]
  They hold at zero as well, hence throughout by interpolation.
  Thus the number of tuples covered in a trial is at most
  $(uU_i)^{\beta_q(k)}$ for Dominating Set and at most
  $u^{k/2}U_i^{\sigma_q(k)}$ for SUM. Summing and using the requirement
  that all $u^k$ tuples be covered proves both assertions.
\end{proof}
This bound applies to the stated charges for padded lists. It allows
irregular batches and overlapping trials. A reduction that exploits
the input values to avoid covering all tuples may have a different
running time.

\section*{Declaration of Generative AI Use}

Generative AI assisted in developing the reductions and proofs.
OpenAI's Codex was used to compare the bounds, check the arguments,
develop the refinements concerning the two possible makespans and
pathwidth, and draft and revise the text and \LaTeX{} source.


\end{document}